\documentclass{amsart}
\usepackage{setspace}
\usepackage{a4}
\usepackage{amsthm}
\usepackage{latexsym}
\usepackage{amsfonts}
\usepackage{graphicx}
\usepackage{textcomp}
\usepackage{cite}
\usepackage{enumerate}
\usepackage{amssymb}
\usepackage{hyperref}
\usepackage{amsmath}
\usepackage{tikz}
\usepackage[mathscr]{euscript}
\usepackage{mathtools}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{lemma} [theorem]{Lemma}

\newtheorem{problem}[theorem]{Problem}
\newtheorem{proposition}[theorem]{Proposition}

\title{This is the title}
\usepackage{fancyhdr}

\begin{document}
	\vspace{0.9cm}	
\hrule\hrule\hrule\hrule\hrule
\vspace{0.3cm}	
\begin{center}
{\bf{Modular Kittaneh Numerical Radius Inequalities}}\\
\vspace{0.3cm}
\hrule\hrule\hrule
\vspace{0.3cm}
\textbf{K. Mahesh Krishna}\\
School of Mathematics and Natural Sciences\\
Chanakya University Global Campus\\
NH-648, Haraluru Village\\
Devanahalli Taluk, 	Bengaluru  North District\\
Karnataka State 562 110 India \\
Email: kmaheshak@gmail.com\\

Date: \today
\hrule\hrule
\end{center}

\vspace{0.5cm}
\textbf{Abstract}: We show that for adjointable morphisms on Hilbert C*-module over  a commutative unital C*-algebra, a version of breakthrough numerical radius inequalities obtained by Kittaneh [\textit{{Stud. Math.}, 2005}] hold.



\hrule

\tableofcontents
\hrule
\section{Introduction}
The \textbf{numerical range} or the \textbf{field of values}  \cite{GUSTAFSONRAO, HALMOS, HORNJOHNSON, GOLDBERGTADMOR, GAUWUBOOK, TOEPLITZ, HAUSDORFF, ISTRATESCU, HALMOS2} of a continuous linear operator $T$ acting on a complex Hilbert space $\mathcal{H}$ (with the inner product linear in the first variable and conjugate linear in the second variable) is defined as 
\begin{align*}
	W_\mathbb{C}(T)\coloneqq \{\langle Th, h\rangle: h \in \mathcal{H}, \|h\|=1\} \subseteq \mathbb{C}
\end{align*}
and the \textbf{numerical radius} of  $T$ is defined as 
\begin{align*}
	w_\mathbb{C}(T)\coloneqq \sup_{h \in \mathcal{H},  \|h\|=1} |\langle Th, h \rangle |\in [0, \infty).
\end{align*}
  Using the Cauchy-Schwarz inequality and the generalized polarization identity  \cite{GUSTAFSONRAO}, we get 
\begin{align}\label{FI}
(\textbf{Classical Numerical Radius Inequalities}) \quad \quad \quad 	\frac{\|T\|}{2}\leq w_\mathbb{C}(T)\leq \|T\|.
\end{align}
Let $\mathcal{B}(\mathcal{H})$ be the C*-algebra of all continuous linear operators acting on $\mathcal{H}$. Inequalities (\ref{FI}) say that the map $w_\mathbb{C}(\cdot):\mathcal{B}(\mathcal{H})\to \mathbb{R}$ is a norm which is equivalent to the operator norm.  
In 2005, Kittaneh made a far reaching generalization of Inequalities (\ref{FI}) \cite{KITTANEH}.
\begin{theorem} \cite{KITTANEH} (\textbf{Kittaneh Numerical Radius Inequalities}) \label{KT}
	Let $T \in \mathcal{B}(\mathcal{H})$. Then 
\begin{align}\label{KI}
	\frac{1}{2}\sqrt{\|T^*T+TT^*\|}\leq w_\mathbb{C}(T)\leq 	\frac{1}{\sqrt{2}}\sqrt{\|T^*T+TT^*\|}.	
\end{align}
\end{theorem}
Since 
\begin{align*}
			\frac{\|T\|}{2}\leq \frac{1}{2}\sqrt{\|T^*T+TT^*\|}\leq	\frac{1}{\sqrt{2}}\sqrt{\|T^*T+TT^*\|}\leq \|T\|, \quad \forall T \in \mathcal{B}(\mathcal{H}),
\end{align*}
Inequalities (\ref{KI}) improve Inequalities (\ref{FI}).
Our fundamental motivation comes from the following question: What is the noncommutative analogue of Theorem \ref{KT}? This is then naturally connected with the notion of Hilbert C*-modules which  are first introduced by Kaplansky \cite{KAPLANSKY} for modules over commutative C*-algebras and later developed for modules over arbitrary C*-algebras by Paschke  \cite{PASCHKE} and Rieffel \cite{RIEFFEL}. 
\begin{definition} \cite{KAPLANSKY, PASCHKE, RIEFFEL}
	Let $\mathcal{A}$ be a  unital C*-algebra. A right module 	$\mathcal{E}$  over $\mathcal{A}$ is said to be a \textbf{semi-inner product C*-module} if there exists a  map $ \langle \cdot, \cdot \rangle: \mathcal{E}\times \mathcal{E} \to \mathcal{A}$ such that the following hold. 
	\begin{enumerate}[\upshape(i)]
		\item $\langle x, x \rangle  \geq 0$, $\forall x \in \mathcal{E}$. 
		\item $\langle x+y, z \rangle  =\langle x, z \rangle+\langle y, z \rangle$, $\forall x,y,z \in \mathcal{E}$.
		\item  $\langle x, ya \rangle  =\langle x, y \rangle a$, $\forall x,y \in \mathcal{E}$, $\forall a \in \mathcal{A}$.
		\item $\langle x, y \rangle=\langle y,x \rangle^*$, $\forall x,y \in \mathcal{E}$.
	\end{enumerate}
\end{definition}
Semi-inner product C*-modules satisfy noncommutative Cauchy-Schwarz inequality. 
\begin{theorem}  \cite{LANCE} \label{NCS} (\textbf{Cauchy-Schwarz-Kaplansky-Paschke-Rieffel Inequality})
	Let $\mathcal{E}$ be a semi-inner product C*-module. Then 
	\begin{align*}
		\langle y, x \rangle \langle x, y \rangle \leq \|\langle x, x \rangle\| \langle y, y \rangle, \quad \forall x, y \in \mathcal{E}.
	\end{align*}
	In particular, 
	\begin{align*}
		\|\langle y, x \rangle\|^2 \leq \|\langle x, x \rangle\| \|\langle y, y \rangle\|, \quad \forall x, y \in \mathcal{E}.
	\end{align*}
\end{theorem}
\begin{definition} \cite{LANCE}
	A semi-inner product C*-module $\mathcal{E}$	is said to be \textbf{inner product C*-module} if $ x \in \mathcal{E}$ satisfies $\langle x, x \rangle  = 0$, then $x=0$.  
\end{definition}	
\begin{definition} \cite{LANCE}
	An inner product C*-module $\mathcal{E}$	is said to be \textbf{Hilbert C*-module} if 	$\mathcal{E}$ is complete w.r.t. the norm $\|x\|\coloneqq \sqrt{\|\langle x, x \rangle\|}$,  $\forall x \in \mathcal{E}$.
\end{definition}	
In this article, we derive noncommutative version of classical numerical radius inequalities and modular version of Kitttaneh numerical radius inequalities.

\section{Modular Kittaneh Numerical Radius Inequalities}
Let $\mathcal{E}$ be a Hilbert C*-module over a unital C*-algebra $\mathcal{A}$. 
Similar to Hilbert space case, we define the \textbf{noncommutative numerical range} of an adjointable morphism $T:\mathcal{E}\to \mathcal{E}$  as 
\begin{align*}
	W_\mathcal{A}(T)\coloneqq \{\langle x, Tx\rangle: x \in \mathcal{E}, \|x\|=1\}\subseteq \mathcal{A}
\end{align*}
and the \textbf{noncommutative numerical radius} of $T$ is defined as 
\begin{align*}
	w_\mathcal{A}(T)\coloneqq \sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, Tx\rangle\|\in [0, \infty).
\end{align*}
Note that our definition of numerical range and radius on Hilbert C*-modules differ from the existing same notion on Hilbert C*-modules \cite{ZAMANI, MEHRAZINAMYARIOMIDVAR, RAJIC}. 
We give various examples. In all following examples, $\mathcal{A}$ is a   unital C*-algebra.
\begin{example}
	\begin{align*}
			W_\mathcal{A}(1)=\{a^*a: a\in \mathcal{A}, \|a\|=1\}
	\end{align*}
and 
	\begin{align*}
	w_\mathcal{A}(1)=1.
\end{align*}
\end{example}
\begin{example}
	Let $d\in \mathbb{N}$ and $I_d$ be the identity matrix of size $d$ by $d$. Then we have 
	\begin{align*}
		W_\mathcal{A}(I_d)=\{\langle x, x\rangle: x \in \mathcal{A}^d, \|x\|=1\}
	\end{align*}
	and 
	\begin{align*}
		w_\mathcal{A}(I_d)= 1.
	\end{align*}
\end{example}
\begin{example}
	Define 
	\begin{align*}
		M\coloneqq \begin{pmatrix}
			0 & 1  \\
			0 & 0 \\
		\end{pmatrix}.
	\end{align*}
	Then 
	\begin{align*}
		W_\mathcal{A}(M)&=\{\langle x, Mx\rangle: x \in \mathcal{A}^2, \|x\|=1\}\\
		&=\left\{a^*b:a, b \in \mathcal{A}, \|a^*a+b^*b\|=1\right\}
	\end{align*}
	and 
	\begin{align*}
		w_\mathcal{A}(M)&=\sup\left\{\|a^*b\|:a, b \in \mathcal{A}, \|a^*a+b^*b\|=1\right\}\\
		&\leq 1.
	\end{align*}
We note that 
\begin{align*}
	a^*bb^*a\leq \frac{a^*a+b^*b}{2}, \quad \forall a, b \in \mathcal{A}. 
\end{align*}
Therefore 
\begin{align*}
	w_\mathcal{A}(M)&=\sup\left\{\|a^*b\|:a, b \in \mathcal{A}, \|a^*a+b^*b\|=1\right\}\\
	&\leq \frac{1}{\sqrt{2}}\sup\{\sqrt{\|a^*a+b^*b\|}:a, b \in \mathcal{A}, \|a^*a+b^*b\|=1\}\\
	&= \frac{1}{\sqrt{2}}.
\end{align*}
\end{example}
\begin{example}
	Let $d\in \mathbb{N}$ and $b_1, \dots, b_d \in \mathcal{A}$. Define $\operatorname{diag}((b_j)_{j=1}^d)$ as the diagonal matrix with diagonal entries $b_1, \dots, b_d$. Then 
	\begin{align*}
		W_\mathcal{A}(\operatorname{diag}((b_j)_{j=1}^d))=\left\{\sum_{j=1}^da_j^*b_ja_j: (a_j)_{j=1}^d\in \mathcal{A}^d, \left\|\sum_{j=1}^da_j^*a_j\right\|=1\right\}
	\end{align*}
	and 
	\begin{align*}
		w_\mathcal{A}(\operatorname{diag}((b_j)_{j=1}^d))&=\sup\left\{\left\|\sum_{j=1}^da_j^*b_ja_j\right\|: (a_j)_{j=1}^d\in 	\mathcal{A}^d, \left\|\sum_{j=1}^da_j^*a_j\right\|=1\right\}.
	\end{align*}
\end{example}
\begin{example}
	Let $R \in \mathbb{M}_{d}(\mathcal{A})$ be the right shift matrix defined by 
	\begin{align*}
		R\coloneqq \begin{pmatrix}
			0 & 0 & 0& \cdots & 0 & 0 & 0\\
			1 & 0 & 0& \cdots & 0 & 0 & 0\\
			0 & 1 & 0& \cdots & 0 & 0 & 0\\
			\vdots &\vdots  &  \vdots & & 	\vdots &\vdots & \vdots\\
			0 & 0 & 0& \cdots & 0 & 0 & 0\\
			0 & 0 & 0& \cdots & 1 & 0 & 0\\
			0& 0 & 0& \cdots & 0 & 1 & 0\\
		\end{pmatrix}.
	\end{align*}
	Thus the action of $R$ is 
	\begin{align*}
		R(a_j)_{j=1}^d=(0, a_1, a_2, \dots, a_{d-1}), \quad \forall (a_j)_{j=1}^d \in \mathcal{A}^d.
	\end{align*}
	We then have 
	\begin{align*}
		\langle  (a_j)_{j=1}^d, R(a_j)_{j=1}^d\rangle =a_2^*a_1+\cdots+ a_d^*a_{d-1}, \quad \forall (a_j)_{j=1}^d \in \mathcal{A}^d.
	\end{align*}
	Hence 
	\begin{align*}
		\|\langle (a_j)_{j=1}^d, R(a_j)_{j=1}^d\rangle\|&=\|a_2^*a_1+\cdots+ a_d^*a_{d-1}\|\\
		&\leq \left\|\sum_{j=2}^da_j^*a_j\right\|^\frac{1}{2}\left\|\sum_{k=1}^{d-1}a_k^*a_k\right\|^\frac{1}{2}\\
		&\leq \left\|\sum_{j=1}^da_j^*a_j\right\|^\frac{1}{2}\left\|\sum_{k=1}^{d}a_k^*a_k\right\|^\frac{1}{2}\\
		&=\left\|\sum_{j=1}^da_j^*a_j\right\|,  \quad \forall (a_j)_{j=1}^d \in \mathcal{A}^d.
	\end{align*}
	Therefore 
	\begin{align*}
			W_\mathcal{A}(R)=\left\{a_2^*a_1+\cdots+ a_d^*a_{d-1}:(a_j)_{j=1}^d \in \mathcal{A}^d, \left\|\sum_{j=1}^{d}a_j^*a_j\right\|=1\right\}
	\end{align*}
and 
\begin{align*}
		w_\mathcal{A}(R)&=\sup\left\{\|a_2^*a_1+\cdots+ a_d^*a_{d-1}\|:(a_j)_{j=1}^d \in \mathcal{A}^d, \left\|\sum_{j=1}^{d}a_j^*a_j\right\|=1\right\}\\
		&\leq 1.
\end{align*}
\end{example}
\begin{example}
	Let $\mathcal{A}$ be a unital C*-algebra and $\ell^2(\mathcal{A})$ be the standard Hilbert C*-module defined by 
	\begin{align*}
		\ell^2(\mathcal{A})\coloneqq \left\{\{a_n\}_{n=1}^\infty: a_n \in \mathcal{A}, \forall n \in \mathbb{N}, \sum_{n=1}^{\infty}a_n^*a_n<\infty\right\}
	\end{align*}
	equipped with the inner product 
	\begin{align*}
		\langle \{a_n\}_{n=1}^\infty, \{b_n\}_{n=1}^\infty\rangle \coloneqq \sum_{n=1}^{\infty}a_n^*b_n
		, \quad \forall \{a_n\}_{n=1}^\infty, \{b_n\}_{n=1}^\infty \in \ell^2(\mathcal{A})
	\end{align*}
	and the norm 
	\begin{align*}
		\|\{a_n\}_{n=1}^\infty\|=\left\|\sum_{n=1}^{\infty}a_n^*a_n\right\|^\frac{1}{2}, \quad \forall \{a_n\}_{n=1}^\infty \in \ell^2(\mathcal{A}).
	\end{align*}
	Let $L$ be the left shift morphism defined by 
	\begin{align*}
		L: \ell^2(\mathcal{A}) \ni \{a_n\}_{n=1}^\infty \mapsto L \{a_n\}_{n=1}^\infty\coloneqq \{a_{n+1}\}_{n=1}^\infty\in \ell^2(\mathcal{A}).
	\end{align*}
	Then 
		\begin{align*}
		W_\mathcal{A}(L)=\left\{\sum_{n=1}^{\infty}a_n^*a_{n+1}:\{a_n\}_{n=1}^\infty \in \ell^2(\mathcal{A}), \left\|\sum_{n=1}^{\infty}a_n^*a_{n}\right\|=1\right\}
	\end{align*}
	and 
	\begin{align*}
		w_\mathcal{A}(L)&=\sup\left\{\left\|\sum_{n=1}^{\infty}a_n^*a_{n+1}\right\|:\{a_n\}_{n=1}^\infty \in \ell^2(\mathcal{A}), \left\|\sum_{n=1}^{\infty}a_n^*a_{n}\right\|=1\right\}\\
		&\leq 1.
	\end{align*}
\end{example}
\begin{example}
		Define 
	\begin{align*}
		A\coloneqq \begin{pmatrix}
			a & b  \\
			c & d \\
		\end{pmatrix}.
	\end{align*}
	Then 
	\begin{align*}
		W_\mathcal{A}(A)&=\{x^*ax+x^*by+y^*cx+y^*dy: x, y \in \mathcal{A}, \|x^*x+y^*y\|=1\}
	\end{align*}
	and 
	\begin{align*}
		w_\mathcal{A}(A)&=\sup\{\|x^*ax+x^*by+y^*cx+y^*dy\|: x, y \in \mathcal{A}, \|x^*x+y^*y\|=1\}\\
		&\leq\|a\|+\|b\|+\|c\|+\|d\|.
	\end{align*} 
\end{example}
Given $r>0$ and $v \in \mathcal{A}$, the closed disc centered at $v \in \mathcal{A}$ of radius $ r$ is defined as 
\begin{align*}
	\mathbb{D}_ \mathcal{A}[v, r]\coloneqq \{z \in \mathcal{A}: \|z-v\|\leq r\}.
\end{align*}
Following are basic properties of noncommutative numerical range and radius. 
\begin{proposition}
	Let $\mathcal{E}$ be a Hilbert C*-module over a unital C*-algebra $\mathcal{A}$. Let 	$T, S :\mathcal{E}\to \mathcal{E}$ be adjointable morphisms and $a,b \in \mathcal{A}$. Let $I$ be the identity morphism on $\mathcal{E}$.
	\begin{enumerate}[\upshape(i)]
		\item $W_\mathcal{A}(T)\subseteq \mathbb{D}_\mathcal{A}[0, \|T\|]$. 
		\item $0\leq  w_\mathcal{A}(T)\leq \|T\|$. 
		\item $W_\mathcal{A}(T+S)\subseteq W_\mathcal{A}(T)+W_\mathcal{A}(S)$. 
		\item $w_\mathcal{A}(S+T)\leq w_\mathcal{A}(S)+w_\mathcal{A}(T)$. 
		\item $W_\mathcal{A}(Ta)=W_\mathcal{A}(T)a$. 
		\item $w_\mathcal{A}(Ta)\leq \|a\|w_\mathcal{A}(T)$. 
		\item $W_\mathcal{A}(T^*)=(W_\mathcal{A}(T))^*$.
		\item $w_\mathcal{A}(T^*)=w_\mathcal{A}(T)$. 
		\item $W_\mathcal{A}(Ta+b)=W_\mathcal{A}(T)a+b$.
		\item $W_\mathcal{A}(\operatorname{Re}(T))=\operatorname{Re}(W_\mathcal{A}(T))$ and  $W_\mathcal{A}(\operatorname{Im}(T))=\operatorname{Im}(W_\mathcal{A}(T))$.
		\item If $T\geq0$, then $W_\mathcal{A}(T)\subseteq \mathcal{A}^+$.
		\item Let $\mathcal{E}_0$ be a Hilbert C*-module over a unital C*-algebra $\mathcal{A}$ such that $\mathcal{E}$ is orthogonally complementable in $\mathcal{E}_0$. If an adjointable morphism $V:\mathcal{E}_0\to \mathcal{E}_0$  is a dilation of $T$, then $W_\mathcal{A}(T)\subseteq W_\mathcal{A}(V)$. 
		\item Let  $\mathcal{E}_1$ be an  orthogonally complementable closed submodule in $\mathcal{E}$. Let $P:\mathcal{E}\to \mathcal{E}_1$  be an onto orthogonal projection.  Then $W_\mathcal{A}(PT_{|\mathcal{E}_1})\subseteq W_\mathcal{A}(T)$. 
		\item $W_\mathcal{A}(U^*TU)=W_\mathcal{A}(T)$  for every unitary morphism $U:\mathcal{E}\to \mathcal{E}$. 
		\item Let $a \in \mathcal{A}$ be such that there exists a $x \in \mathcal{E}$ with $Tx=xa$ and $\langle x, x \rangle=1$. Then $a \in W_\mathcal{A}(T)$. In other words, 
		\begin{align*}
			\sigma_1(T)\coloneqq	\{a \in \mathcal{A}: \exists x \in  \mathcal{E}, Tx=xa, \langle x, x \rangle=1\} \subseteq	W_\mathcal{A}(T)
		\end{align*}
		and 
		\begin{align*}
			\|a\|\leq w_\mathcal{A}(T), \quad \forall a \in \sigma_1(T).
		\end{align*}
		\item 
		\begin{align*}
			w_\mathcal{A}(ST+TS)\leq\frac{w_\mathcal{A}((S+T)^2)+w_\mathcal{A}((S-T)^2)}{2}. 
		\end{align*}
		In particular, if $ST=TS$, then
		\begin{align*}
			w_\mathcal{A}(ST)\leq\frac{w_\mathcal{A}((S+T)^2)+w_\mathcal{A}((S-T)^2)}{4}. 
		\end{align*} 
		\item If a sequence $\{T_n\}_{n=1}^\infty $ of adjointable morphisms on $\mathcal{E}$ converges to an adjointable morphism  $T $ on $\mathcal{E}$ in the morphism norm, then the  sequence $\{w_\mathcal{A}(T_n)\}_{n=1}^\infty$ converges to $w_\mathcal{A}(T)$ in the norm.
	\end{enumerate}	
\end{proposition}
We next derive a noncommutative analogue of Inequalities (\ref{FI}).
\begin{theorem}
Let $\mathcal{E}$ be a Hilbert C*-module over a unital C*-algebra $\mathcal{A}$. Let 	$T :\mathcal{E}\to \mathcal{E}$ be an adjointable morphism. Then 	
\begin{align}\label{1}
	\frac{\|T\|}{4}\leq w_\mathcal{A}(T)\leq \|T\|.
\end{align}
\end{theorem}
\begin{proof}
	For $x, y \in \mathcal{E}$. Then 
	\begin{align*}
	4\langle y, Tx \rangle=	\langle x+y, T(x+y)\rangle -\langle x-y, T(x-y)\rangle +i	\langle x+iy, T(x+iy)\rangle -i\langle x-iy, T(x-iy)\rangle.
	\end{align*}
Therefore 
\begin{align*}
	4\|T\|&=	4\sup_{x, y \in \mathcal{E}, \|x\|=\|y\|=1}\|\langle y, Tx \rangle\|\\
	&=\sup_{x, y \in \mathcal{E}, \|x\|=\|y\|=1}\|\langle x+y, T(x+y)\rangle -\langle x-y, T(x-y)\rangle +i	\langle x+iy, T(x+iy)\rangle -i\langle x-iy, T(x-iy)\rangle\|\\
	&\leq w_\mathcal{A}(T)\sup_{x, y \in \mathcal{E}, \|x\|=\|y\|=1}(\|x+y\|^2+\|x-y\|^2+\|x+iy\|^2+\|x-iy\|^2)\\
	&\leq  w_\mathcal{A}(T)\sup_{x, y \in \mathcal{E}, \|x\|=\|y\|=1}((\|x\|+\|y\|)^2+(\|x\|+\|y\|)^2+(\|x\|+\|y\|)^2+(\|x\|+\|y\|)^2)\\
	&=16w_\mathcal{A}(T).
\end{align*}
\end{proof}
We next derive modular version of Kittaneh numerical radius inequalities with the help of the following lemma. 
\begin{lemma}\label{L}
Let $\mathcal{E}$ be a Hilbert C*-module over a unital C*-algebra $\mathcal{A}$. Let 	$T :\mathcal{E}\to \mathcal{E}$ be an adjointable self-adjoint morphism. Then 
	\begin{align*}
	\sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, Tx \rangle\|\leq \|T\|\leq 2 \sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, Tx \rangle\|.
\end{align*}
In other words, 
\begin{align*}
		\frac{\|T\|}{2}\leq w_\mathcal{A}(T)\leq \|T\|.
\end{align*}
\end{lemma}
\begin{proof}
	We clearly have the first inequality. Define 
	\begin{align*}
		M \coloneqq \sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, Tx \rangle\|.
	\end{align*}
Now let $x, y \in \mathcal{E}$. Then 
	\begin{align*}
		\langle x+y, T(x+y)\rangle -\langle x-y, T(x-y)\rangle =2(\langle x, Ty \rangle +\langle y, Tx \rangle).
	\end{align*}
	Therefore
	\begin{align*}
		\|\langle x, Ty \rangle +\langle y, Tx \rangle\|&\leq \frac{1}{2}(\|\langle x+y, T(x+y)\rangle\|+\|\langle x-y, T(x-y)\rangle\|)\\
		&\leq  \frac{1}{2}(M\|x+y\|^2+M\|x-y\|^2)\\
		&\leq M(\|x\|^2+\|y\|^2+2\|x\|\|y\|).
	\end{align*}
	Since, $T$ is self-adjoint, 
	\begin{align}\label{AE}
		\|\langle x, Ty \rangle +\langle Ty, x \rangle\|\leq M(\|x\|^2+\|y\|^2+2\|x\|\|y\|), \quad \forall x, y \in \mathcal{E}.
	\end{align}
	For a given $z \in \mathcal{E}$ with $ \|z\|=1$ and $\|Tz\|\neq 0$,  we take 
	\begin{align*}
		x=\frac{Tz}{\|Tz\|}, \quad y = z
	\end{align*}
	in Inequality (\ref{AE}). Then we have 
	\begin{align*}
		2\|Tz\|\leq 4M.
	\end{align*}
	By varying $z \in \mathcal{E}$ with $\|z\|=1$ we get $\|T\|\leq 2M$. 
\end{proof}
\begin{theorem}\label{NK}
Let $\mathcal{E}$ be a Hilbert C*-module over a unital commutative C*-algebra $\mathcal{A}$. Let 	$T :\mathcal{E}\to \mathcal{E}$ be an adjointable morphism. Then 	
\begin{align}\label{2}
	\frac{\sqrt{\|T^*T+TT^*\|}}{4}\leq w_\mathcal{A}(T)\leq 	\frac{1}{\sqrt{2}}\sqrt{\|T^*T+TT^*\|}.
\end{align}
\end{theorem}
\begin{proof}
	Define 
	\begin{align*}
		A\coloneqq \frac{T+T^*}{2}, \quad 	B\coloneqq \frac{T-T^*}{2i}.
	\end{align*}
Then $A$ and $B$ are self-adjoint, $T=A+iB$,  $T^*=A-iB$ and 
\begin{align*}
	2A^2+2B^2=T^*T+TT^*.
\end{align*} Let $x\in\mathcal{E}$.  Using Theorem \ref{NCS} and since $\mathcal{A}$ is commutative, we get 
\begin{align*}
	\langle x, Tx \rangle	\langle Tx, x \rangle &=\langle x, (A+iB)x \rangle	\langle (A+iB)x, x \rangle\\
	&=(\langle x, Ax \rangle+i	\langle x, Bx \rangle)(\langle Ax, x  \rangle-i	\langle Bx,x \rangle)\\
	&=	\langle x, Ax \rangle	\langle Ax, x \rangle+\langle x, Bx \rangle	\langle Bx, x \rangle\\
	&\geq \frac{1}{2}(\langle x, Ax \rangle	\pm \langle x, Bx \rangle)(\langle Ax, x \rangle	\pm \langle Bx, x \rangle)\\
	&=\frac{1}{2}\langle x, (A\pm B)x \rangle\langle (A\pm B)x,x \rangle.
\end{align*}
Hence by using Lemma \ref{L},
\begin{align*}
w_\mathcal{A}(T)^2&= \sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, Tx \rangle\|^2\\
&= \sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, Tx \rangle	\langle Tx, x \rangle \|\\
&\geq \frac{1}{2}\sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, (A\pm B)x \rangle\langle (A\pm B)x,x \rangle\|\\
&= \frac{1}{2}\sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, (A\pm B)x \rangle\|^2\\
&\geq  \frac{1}{2} \frac{1}{4}\|A\pm B\|^2\\
&\geq \frac{1}{8}\|A\pm B\|^2.
\end{align*}
Therefore
\begin{align*}
	2w_\mathcal{A}(T)^2&\geq \frac{1}{8}\|A+B\|^2+\frac{1}{8}\|A-B\|^2\\
	&=\frac{1}{8}\|(A+B)^2\|+\frac{1}{8}\|(A-B)^2\|\\
	&\geq \frac{1}{8}\|(A+B)^2+(A-B)^2\|\\
	&= \frac{1}{8}\|2A^2+2B^2\|\\
	&=\frac{1}{8}\|T^*T+TT^*\|.
\end{align*}
Now again using commutativity of C*-algebra and Theorem \ref{NCS},
\begin{align*}
		\langle x, Tx \rangle	\langle Tx, x \rangle &=\langle x, (A+iB)x \rangle	\langle (A+iB)x, x \rangle\\
	&=(\langle x, Ax \rangle+i	\langle x, Bx \rangle)(\langle Ax, x  \rangle-i	\langle Bx,x \rangle)\\
	&=	\langle x, Ax \rangle	\langle Ax, x \rangle+\langle x, Bx \rangle	\langle Bx, x \rangle\\
	&\leq \|x\|^2	\langle Ax, Ax \rangle+\|x\|^2	\langle Bx, Bx \rangle\\
	&=\|x\|^2	\langle x, A^2x \rangle+\|x\|^2\langle x, B^2x \rangle\\
	&=\|x\|^2\langle x, (A^2+B^2)x \rangle.
\end{align*}
Therefore 
\begin{align*}
	w_\mathcal{A}(T)^2&= \sup_{x \in \mathcal{E}, \|x\|=1}\|\langle x, Tx \rangle\|^2\\
	&\leq \sup_{x \in \mathcal{E}, \|x\|=1}\|x\|^2\|\langle x, (A^2+B^2)x \rangle\|\\
	&\leq \sup_{x \in \mathcal{E}, \|x\|=1}\|x\|\|A^2+B^2\|\|x\|\\
	&=\|A^2+B^2\|\\
	&= \frac{1}{2}\|T^*T+TT^*\|.
\end{align*}
\end{proof}
We note that for any adjointable morphism $T :\mathcal{E}\to \mathcal{E}$, 
\begin{align*}
\frac{\|T\|}{4}	\leq \frac{\sqrt{\|T^*T+TT^*\|}}{4}\leq  \sqrt{\|T^*T+TT^*\|}\leq \|T\|.
\end{align*}	
Therefore Inequalities (\ref{2}) improve Inequalities (\ref{1}) over commutative C*-algebras.  We wish to note that Abu-Omar and Kittaneh \cite{ABUOMARKITTANEH} and Bhunia, Bag and Paul \cite{BHUNIABAGPAUL} improved Theorem \ref{KT} but the techniques used by them do not seem to carry over to Hilbert C*-modules.

\section{Noncommutative Toeplitz-Hausdorff Problem}
The celebrated Toeplitz-Hausdorff theorem says that the numerical range is always a convex subset of  $\mathbb{C}$ \cite{HAUSDORFF, TOEPLITZ, HALMOS, HORNJOHNSON, GUSTAFSONRAO, GAUWUBOOK, LI}. We formulate the following problem. 
\begin{problem}
	What is noncommutative version of Toeplitz-Hausdorff Theorem (fundamental theorem of the numerical range)?
\end{problem}

\section{Noncommutative Crouzeix and von Neumann Inequality Problems}
Breakthrough Crouzeix theorem says following. 
\begin{theorem} \cite{CROUZEIX, CROUZEIX2, CROUZEIX3, BICKELGORKIN, RANSFORDSCHWENNINGER} (\textbf{Crouzeix Theorem}) 
	For every $d \in \mathbb{N}$ and for every matrix $M\in \mathbb{M}_{d}(\mathbb{C})$, we have 
	\begin{align*}
		(\text{\textbf{Crouzeix-Palencia Inequality}})	\quad \quad \quad	\|p(M)\|\leq (1+\sqrt{2}) \sup\left\{|p(z)|: z \in W_\mathbb{C}(M)\right\},  \quad \forall p \in \mathbb{C}[z].
	\end{align*}	
\end{theorem}
We formulate following problem. 
\begin{problem} (\textbf{Noncommutative Crouzeix Problem})
	Let $\mathcal{A}$ be a unital C*-algebra.  Whether there is a universal constant $R_\mathcal{A}$ (which may depend upon $\mathcal{A}$) satisfying following: For every $d \in \mathbb{N}$ and for every matrix $M\in \mathbb{M}_{d}(\mathcal{A})$, we have 
	\begin{align*}
		\|p(M)\|\leq R_\mathcal{A} \sup\left\{\|p(z)\|: z \in W_\mathcal{A}(M)\right\},  \quad \forall p(z)=a_0+za_1+z^2a_2+\cdots+z^na_n \in \mathcal{A}[z].
	\end{align*}
We conjecture that $R_\mathcal{A}$ exists and  $R_\mathcal{A}=4$.
\end{problem}
An inequality which is very close to Crouzeix inequality is the von Neumann inequality. 
\begin{theorem} \label{VT}
	\cite{VONNEUMANN, NAGY, NAGYFOIASBOOK, DELYONDELYON} (\textbf{von Neumann Theorem}) 
For every $d \in \mathbb{N}$ and for every matrix $M\in \mathbb{M}_{d}(\mathbb{C})$ with $\|M\|\leq 1$,  we have 
\begin{align*}
	(\textbf{von Neumann Inequality})	\quad \quad \quad 	\|p(M)\|\leq  \sup\left\{|p(z)|: z \in \mathbb{C}, |z|\leq 1\right\},  \quad \forall p \in \mathbb{C}[z].
\end{align*}	
\end{theorem}
Based on Theorem \ref{VT}  we formulate following problem. 
\begin{problem} (\textbf{Noncommutative von Neumann Inequality Problem}) 
	Let $\mathcal{A}$ be a unital C*-algebra. Whether there is a universal constant $R_\mathcal{A}$ (which may depend upon $\mathcal{A}$) satisfying the following: For every $d \in \mathbb{N}$ and for every $A\in \mathbb{M}_{d}(\mathcal{A})$ with $\|A\|\leq 1$, we have 
	\begin{align*}
		\|p(A)\|\leq R_\mathcal{A} \sup\left\{\|p(z)\|: z \in \mathcal{A}, \|z\|\leq 1\right\},  \quad \forall p(z)=a_0+za_1+z^2a_2+\cdots+z^na_n\in \mathcal{A}[z].
	\end{align*}
\end{problem}
Theorem \ref{VT} has been extended by Ando for two variables \cite{ANDO, NAGYFOIASBOOK}.
Note that Ando theorem cannot be extended to more than two commuting matrices \cite{VAROPOULOS, CRABBDAVIE}. We observe that the Halmos dilation \cite{HALMOS2}, Egervary dilation \cite{LEVYSHALIT, EGERVARY} and  Sz.-Nagy dilation (Schaffer construction) \cite{SCHAFFER} carry over to adjointable morphisms on Hilbert C*-modules \cite{POPOVICI} but this result will not give noncommutative von Neumann inequality.
We also observe that the proof of Ando dilation \cite{ANDO} for commuting operators on Hilbert space will not carry over to commuting adjointable morphisms on Hilbert C*-modules (mainly because closed submodules need not be orthogonally complementable and C*-algebras need not have the invariant basis number property).

\section{Noncommutative Power Inequality Problem}
Surprising power inequality for numerical radius says the following. 
\begin{theorem}\cite{PEARCY}
	For every bounded linear operator $T$ on a Hilbert space,
	\begin{align*}
		(\textbf{Power Inequality})	\quad \quad \quad 		w_\mathbb{C}(T^n)\leq \left(w_\mathbb{C}(T)\right)^n, \quad \forall n \in \mathbb{N}.
	\end{align*}
\end{theorem}
We formulate the following problem. 
\begin{problem}(\textbf{Noncommutative Power Inequality Problem})
	Let $T :\mathcal{E}\to \mathcal{E}$ be an adjointable  morphism. Whether 
	\begin{align*}
		w_\mathcal{A}(T^n)\leq \left(w_\mathcal{A}(T)\right)^n, \quad \forall n \in \mathbb{N}?
	\end{align*}
\end{problem}

\section{Noncommutative Berger Power Dilation Problem}
Berger obtained the following result connecting numerical radius and dilation theory. 
\begin{theorem}\cite{GUSTAFSONRAO, NAGYFOIASBOOK} For a continuous linear operator $T: \mathcal{H}\to  \mathcal{H}$, the following are equivalent. 
	\begin{enumerate}
		\item $w_\mathbb{C}(T)\leq 1$. 
		\item There exist a Hilbert space $\mathcal{H}_0$ which contains $\mathcal{H}$ isometrically,  $P_\mathcal{H}:\mathcal{H}_0\to \mathcal{H}$ an onto orthogonal projection and unitary  operator $U:\mathcal{H}_0\to \mathcal{H}_0$ such that 
		\begin{align*}
			T^nh=2P_\mathcal{H} U^nh, \quad \forall n \in \mathbb{N}, \forall h \in \mathcal{H}.
		\end{align*}
	\end{enumerate}
\end{theorem}
	We ask for the following.
	\begin{problem}
			What is noncommutative version of  Berger power dilation?
	\end{problem}
\section{Noncommutative Johnson Numerical Range Problem}
In 1974, Johnson derived following important result.
\begin{theorem} \label{JT}\cite{JOHNSON} (\textbf{Johnson Numerical Range Theorem})
	For every  $A =[a_{j,k}]_{1\leq j \leq d, 1\leq k \leq d}\in \mathbb{M}_{d}(\mathbb{C})$, 
	\begin{align*}
		W_\mathbb{C}(A)\subseteq \mathbb{D}\left[0, \frac{1}{2}\max_{1\leq j \leq d}\left\{\sum_{k=1}^{d}(|a_{j,k}|+|a_{k,j}|)\right\}\right].
	\end{align*}
	In particular, 
	\begin{align*}
		(\textbf{Johnson Numerical Radius Inequality})	\quad w_\mathbb{C}(A)\leq \frac{1}{2}\max_{1\leq j \leq d}\left\{\sum_{k=1}^{n}(|a_{j,k}|+|a_{k,j}|)\right\}.
	\end{align*}
\end{theorem}
We ask following problem. 
\begin{problem} (\textbf{Noncommutative Johnson Numerical Range Problem})
	What is noncommutative version of Johnson numerical range theorem?
	\end{problem}

\section{Noncommutative Holbrook Numerical Radius Inequality Problem}
In 1969, Holbrook, derived following result for commuting product. 
\begin{theorem} \cite{HOLBROOK}\label{HI}
	Let $A, B  $ be continuous linear operators on the same Hilbert space such that $AB=BA$. Then 
	\begin{align*}
		(\textbf{Holbrook Numerical Radius Inequality for Commuting Product}) \quad w_\mathbb{C}(AB)\leq 2 w_\mathbb{C}(A)w_\mathbb{C}(B).
	\end{align*}
\end{theorem}
For arbitrary operators, Holbrook derived the following result.
\begin{theorem} \cite{HOLBROOK}\label{HI2}
	Let $A, B $ be continuous linear operators on the same Hilbert space. Then 
	\begin{align*}
		(\textbf{Holbrook Numerical Radius Inequality for Product}) \quad w_\mathbb{C}(AB+BA)\leq 4 w_\mathbb{C}(A)w_\mathbb{C}(B).
	\end{align*}
\end{theorem}
We formulate the following problem. 
\begin{problem}
	What is noncommutative version of Holbrook numerical radius inequality for product?
\end{problem}
 \section{Acknowledgments}
This paper was partly developed at the Lodha Mathematical Sciences Institute (LMSI), Mumbai, India, while the author was attending the thematic program “Surface Group Representation and Analytic Group Theory” from 9 to 27 November 2026. The author would like to thank the LMSI and its founders for this opportunity.

 \bibliographystyle{plain}

\end{document}